\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={A Phase-Separated State Gives the Hubbard Doping Energy Within 3.6 Percent at Strong Repulsion and Light Doping},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\Sb}{\mathbf{S}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\dd}{\,d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\kb}[1]{\lvert #1\rangle\langle #1\rvert}
\DeclareMathOperator{\Tr}{Tr}

\title[Doping energy of the Hubbard model at strong repulsion]{A Phase-Separated State Gives the Hubbard Doping Energy Within 3.6 Percent at Strong Repulsion and Light Doping}
\author{Dave Goel}
\subjclass[2020]{Primary 82B10; Secondary 82B20, 81V74, 35P15}
\keywords{Hubbard model, $t$-$J$ model, phase separation, doped antiferromagnet, Nagaoka ferromagnetism, strong coupling, magnetic Schr\"odinger operators, Lieb--Thirring inequalities}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25581878}{December 23, 2026, 22:00 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/WLWHW.CSJJW}{mathpreprints.org/WLWHW.CSJJW}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Emery, Kivelson and Lin argued that a lightly doped antiferromagnetic insulator separates into two phases. At strong repulsion one expects an undoped antiferromagnet next to a hole-rich ferromagnetic metal. We prove quantitative statements about this picture for the Hubbard model on the square and the simple cubic lattice. At infinite repulsion we take the thermodynamic limit at a fixed hole density and then let the density tend to zero. We show that no quantum state, whatever its spin correlations, has less than $0.929$ (square lattice) or $0.941$ (cubic lattice) times the kinetic energy of the fully polarized state, to leading order in the density. Here the kinetic energy of the holes is measured from the bottom of their band. In a second limit, again in large volume, the repulsion $U$ tends to infinity and the hole density to zero, such that the density times $(U/4)^{d/(d+2)}$, in dimension $d$, tends to a positive number $c$ below a bound that is given by the ground state energy of the Heisenberg model. It is known for small $c$ that every translation-averaged local spin limit of ground states is a mixture of a saturated ferromagnet and an antiferromagnetic state of minimal Heisenberg energy. We show that the doping energy per hole, after subtraction of the constant $\frac U2-2d$, agrees with that of an undoped antiferromagnet next to a polarized metal up to at most $3.6$ percent, and that the weight of the ferromagnet lies within $27$ percent (square) or $34$ percent (cubic) of the value that this picture predicts. The proof assigns to every mesoscopic cell of the lattice a direction and a set of flipped spins, and reduces the problem to one-particle operators with arbitrary magnetic phases and an arbitrary set of missing bonds. We control the missing bonds by a small energy cost at their ends, and prove for the resulting operators a low-energy trace inequality with the constant of Laptev and Weidl.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/WLWHW.CSJJW}{mathpreprints.org/WLWHW.CSJJW} and \href{https://github.com/david44hello/paper_phase-separated-state-hubbard-doping-energy/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-23, 22:00 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25581878}{doi:10.5281/zenodo.25581878} (latest \href{https://doi.org/10.5281/zenodo.25581877}{25581877}) \textperiodcentered{} \href{https://github.com/david44hello/paper_phase-separated-state-hubbard-doping-energy/tree/v1}{GitHub v1}
\item \textbf{2026-12-24, 06:30 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25587410}{doi:10.5281/zenodo.25587410} \textperiodcentered{} \href{https://github.com/david44hello/paper_phase-separated-state-hubbard-doping-energy/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean~4 source: \url{https://github.com/david44hello/paper_phase-separated-state-hubbard-doping-energy/tree/main/lean}}
\setcounter{footnote}{2}

\section{Results}

\subsection{The model}
Let $d=2$ or $3$, $\Lambda=(\Z/L\Z)^d$ with $L\ge4$ even, and $N=L^d$. The Hubbard model on $\Lambda$ is
\[
 H=V_{\rm hop}+\frac U2\sum_{x}(n_x-1)^2,\qquad V_{\rm hop}=-\sum_{\langle x,y\rangle,\sigma}\big(c^\dagger_{x\sigma}c_{y\sigma}+c^\dagger_{y\sigma}c_{x\sigma}\big),
\]
where $\langle x,y\rangle$ runs over the unoriented nearest neighbor bonds, $\sigma\in\{\uparrow,\downarrow\}$, $n_x=\sum_\sigma c^\dagger_{x\sigma}c_{x\sigma}$ and $U>0$. Let $E_h$ be its lowest energy with $N-h$ electrons, $0\le h\le N$, and $\delta=h/N$ the hole density. Let $\Pi$ be the projection onto the states with no doubly occupied site. On its range, with $h$ holes, we put
\[
 K=\Pi V_{\rm hop}\Pi+2dh,\qquad H_{tJ}=\Pi V_{\rm hop}\Pi-J\sum_{\langle x,y\rangle}P_{xy},\qquad J=\frac4U .
\]
$P_{xy}$ is zero unless both sites carry one electron, and then it is the projection $\frac14-\Sb_x\cdot\Sb_y$ onto the singlet, where $\Sb_x$ is the spin at $x$. Let $F_h$ be the lowest energy of $H_{tJ}$ with $h$ holes. The operator $K\ge0$ is the kinetic energy of the holes, measured from the bottom $-2d$ of the band. At infinite repulsion it is the energy, up to the constant $h(\frac U2-2d)$. States may be mixed.

If all spins are parallel, the holes are free spinless fermions. In the thermodynamic limit their lowest kinetic energy per site at low density $\rho$ is $K_d\,\rho^{1+2/d}$ to leading order, where
\[
 K_d=\frac d{d+2}\,(2\pi)^2\abs{B_1}^{-2/d}
\]
and $\abs{B_1}$ is the volume of the unit ball. So $K_2=2\pi$ and $K_3=\frac35(6\pi^2)^{2/3}$.

\subsection{Infinite repulsion}
For $0<\rho<1$ let $e_\infty(\rho)$ be the lower limit, as $L\to\infty$ and $h/N\to\rho$, of the smallest value of $\langle K\rangle/N$ over all states with $h$ holes. Put
\begin{equation}\label{eq:theta}
 \theta_2=2\Big(\frac35\Big)^{3/2}=0.9295\ldots,\qquad \theta_3=\Big(\frac{100}{27\pi}\Big)^{2/3}\Big(\frac35\Big)^{1/3}=0.9412\ldots
\end{equation}

\begin{theorem}\label{thm:infinite}
For $d=2$ and $d=3$,
\[
 \theta_d K_d\ \le\ \liminf_{\rho\to0}\frac{e_\infty(\rho)}{\rho^{1+2/d}}\ \le\ \limsup_{\rho\to0}\frac{e_\infty(\rho)}{\rho^{1+2/d}}\ \le\ K_d .
\]
\end{theorem}

So in the thermodynamic limit at infinite repulsion no arrangement of the spins, classical or entangled, lowers the kinetic energy of a dilute gas of holes by more than $7.1$ percent ($d=2$) or $5.9$ percent ($d=3$) below that of the polarized state, to leading order in the density. The order of the limits matters. For two holes on a large torus the polarized state has to put one hole into a state of nonzero momentum, and a spiral of the spins has a lower energy \cite{DW}, on the square torus by a fixed fraction \cite{Misaki}.

\subsection{Strong repulsion}
Let $R=J^{-1/(d+2)}$, and let $a$ be the limit of $-F_0/(JN)$ as $L\to\infty$, which is the largest possible density of singlets. A hole in a ferromagnetic cube of side $R$ has a lowest kinetic energy of order $R^{-2}$, and the cube costs an exchange energy of the same order. Let $\rho R^{-d}$ be the number of holes per site in a large polarized region. Since $J=R^{-d-2}$, each hole then costs
$R^{-2}(K_d\rho^{2/d}+a/\rho)$ to leading order. This is smallest at
\[
 \rho_*=\Big(\frac{ad}{2K_d}\Big)^{d/(d+2)},\qquad\text{with the value }\kappa_dR^{-2},\qquad \kappa_d=\Big(1+\frac2d\Big)K_d\,\rho_*^{2/d}.
\]
The doping energies are
\[
 X_h=E_h-E_0-h\Big(\frac U2-2d\Big),\qquad Y_h=F_h-F_0+2dh .
\]
We consider limits of the form
\begin{equation}\label{eq:limit}
 R\to\infty,\qquad L/R\to\infty,\qquad \delta R^d\to c .
\end{equation}
In \cite{G} it is shown that there is $c_0>0$ such that for $0<c<c_0$ every translation-averaged local spin limit of ground states, of $H$ or of $H_{tJ}$, has the form
\begin{equation}\label{eq:mixture}
 p\,\omega_{\rm sat}+(1-p)\,\omega_{\rm AF},
\end{equation}
where $\omega_{\rm sat}$ and $\omega_{\rm AF}$ are translation invariant states of spins $\frac12$ on $\Z^d$, $\omega_{\rm sat}$ is supported in every finite window on the totally symmetric spin states, and $\omega_{\rm AF}$ has the minimal Heisenberg energy density. By a translation-averaged local spin limit we mean a limit, along a subsequence, of the expectations of all local spin observables after averaging over the translations of the torus. The fraction of the sites without a spin tends to zero. In \cite{G} the weight $p$ is bounded from above and below by unspecified multiples of $c$, and $R^2X_h/h$ by unspecified positive constants. If the holes fill a polarized region with the optimal density $\rho_*R^{-d}$ and the rest is undoped, then $p=c/\rho_*$ and $R^2X_h/h\to\kappa_d$. This is Conjecture 9.1 of \cite{G}.

Let $q_d^-<1<q_d^+$ be the two positive solutions of
\begin{equation}\label{eq:q}
 d\,\theta_d\,q^{-2/d}+2q=d+2 .
\end{equation}
For $d=2$ they are $1\mp\sqrt{1-\theta_2}$. Numerically
\[
 [q_2^-,q_2^+]\subset[0.734,\,1.266],\qquad [q_3^-,q_3^+]\subset[0.687,\,1.337].
\]

\begin{theorem}\label{thm:strong}
Let $d=2$ or $3$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item If $0<c<\rho_*$, then in the limit \eqref{eq:limit}
\[
 \theta_d^{\,d/(d+2)}\kappa_d\ \le\ \liminf\frac{R^2X_h}h\ \le\ \limsup\frac{R^2X_h}h\ \le\ \kappa_d ,
\]
and the same holds for $Y_h$. Here $\theta_2^{1/2}>0.964$ and $\theta_3^{3/5}>0.964$.
\item If $0<c<\rho_*/q_d^+$, then every translation-averaged local spin limit of ground states of $H$ or $H_{tJ}$ is of the form \eqref{eq:mixture}, with
\[
 q_d^-\,\frac c{\rho_*}\ \le\ p\ \le\ q_d^+\,\frac c{\rho_*}\ <1 .
\]
\end{enumerate}
\end{theorem}

The same statements hold if $L\to\infty$ with $h/N\to\delta$ is taken first, at fixed $0<\delta<1$ and $U$, and then $R\to\infty$ with $\delta R^d\to c$. This follows by choosing diagonal sequences, as in \cite{G}. For comparison, for a single hole $R^2X_1\to C_1$ as $R\to\infty$ and $L/R\to\infty$, with $C_1/\kappa_2=1.70\ldots$ in two dimensions \cite{G}. So a dilute gas of one-hole polarons is far from optimal.

\begin{remark}[What is not shown]
The theorems concern the limit $U\to\infty$ with the hole density going to zero, and local observables. They do not say that the holes form one connected region, they do not exclude polarons with a large bounded number of holes, and they do not show that the energy is an affine function of the density at a fixed value of $U$.
\end{remark}

\begin{remark}[The constant]\label{rem:constant}
The constant $\theta_d$ enters only through the trace inequality of Corollary~\ref{cor:trace}. In the proof of Theorem~\ref{thm:strong} we use it for the potentials $V=\mu-QR^{-2}s_+$, where $s_+\ge0$ is a local density of singlets and $Q$ is large. If for these potentials, with fixed $m=\mu R^2$ and $Q$, the right side could be replaced by $(1+o(1))L_{1,d}\sum_xV(x)_+^{1+d/2}$ as $R\to\infty$, uniformly in the phases and in the domain, then our proof would give $p=c/\rho_*$ and $R^2X_h/h\to\kappa_d$ for all $0<c<\rho_*$. For general potentials this is false in two dimensions \cite{LT}. For constant $V$ the corresponding inequality in the continuum concerns the magnetic Dirichlet Laplacian. It is known for constant fields \cite{ELV} and, in two dimensions, for fields that vanish outside of finitely many points \cite{LPS}. For arbitrary fields it is open, see \cite{FH}.
\end{remark}

\subsection{Idea of the proof}
The difficulty is that the spins may turn slowly on the scale of the Fermi wave length, may be entangled, and may react to a hole near by. A slowly turning background acts on the holes like a magnetic field, about which nothing is known in advance.

\begin{enumerate}[leftmargin=1.7em]
\item \emph{Labels.} We cut the lattice into cells of side $l$. The spins of a cell with total spin $j$ are resolved into states with a direction $\chi$ on the sphere and a set $B$ of flipped sites. This is an exact resolution of the identity. For a given label the state is an antisymmetric function of the positions of the holes. Its values are numbers, or lie in one fixed auxiliary space if the state is mixed. So the one-particle density matrix of this function is at most the square of its norm, as for spinless fermions, and no spin multiplicity is left. The squares of the norms for all labels add up to one. Hops inside a cell do not change the label, unless they meet a flipped site.
\item \emph{Missing bonds.} We give up all hops onto a flipped site, all hops between cells whose directions differ by more than a small angle, and the hops across the walls of a cell that contains another hole or many flipped spins. If a hole sits at the end of such a bond, then loops of the hole detect the wrong spin, or two holes are close to each other. On the average over the labels, and up to a small remainder, this costs an energy of order $l^{-2}$.
\item \emph{Lines.} The missing bonds may form any pattern, for example closed shells around small islands. We do not analyze the pattern. Let $\varepsilon$ be the Fermi momentum, so that the holes have energies of order $\varepsilon^2$. On a \emph{line} of the lattice, an energy $\beta$ at a single site acts like a delta potential. It stops a wave of momentum $\varepsilon$ if $\beta\gg\varepsilon$, and here $\beta$ is of order $l^{-2}\gg\varepsilon$. We show that such an energy at the ends of the missing bonds restores the full kinetic energy for momenta of order $\varepsilon$. The proof of Laptev and Weidl \cite{LW} for their sharp trace inequality also works line by line. It therefore accepts this input, for arbitrary magnetic phases.
\item \emph{Walls.} A hop across a wall between two cells takes a spin from one cell to the other, and this changes the resolution. So these hops are described only up to an error. We use the wall bonds only with a small weight of order $1/l$. This multiplies the errors by $1/l$, and on a line it hardly changes the kinetic energy.
\end{enumerate}
The conditions on the cells are $\varepsilon^{-1/(d+1)}\ll l\ll\varepsilon^{-1/2}$. They are compatible exactly for $d\ge2$.

\subsection{Relation to earlier work}
The conjecture that a lightly doped antiferromagnet separates into two phases goes back to Emery, Kivelson and Lin \cite{EKL}. That one hole at infinite repulsion makes the system ferromagnetic is Nagaoka's theorem \cite{Nagaoka}. The value $c/\rho_*$ of the ferromagnetic fraction was found, for $d=2$, by Eisenberg, Berkovits, Huse and Altshuler \cite{EBHA} in a semiclassical calculation. Lieb asks in Problem 2 of his review \cite{LiebReview} for which densities the ground state at infinite repulsion has a spin proportional to the volume. The polarized state need not be optimal. On suitable tori the ground state with two holes is not saturated \cite{DW}, and Misaki \cite{Misaki} proved recently that on large square tori the gain is of order $L^{-2}$ and the loss of spin of order $L^2$. For $d=2$ and hole densities of at least $0.239986$, Eriksson \cite{Eriksson} proved that an extensive energy and an extensive part of the spin are lost. Theorem~\ref{thm:infinite} limits what can be gained at low density. For the Falicov and Kimball model, in which one spin species does not move, segregation at fixed large repulsion was proved by Freericks, Lieb and Ueltschi \cite{FLU}.

Constants $C,c>0$ depend only on the dimension and may change from line to line, except for the number $c$ in \eqref{eq:limit}. Inner products are linear in the second variable. The negative part of a self-adjoint operator $A$ is $A_-\ge0$.

\section{Holes and loops}\label{sec:loops}

We use the representation of \cite[Section 2]{G}. For $A\subset\Lambda$ let $\cS_A=\bigotimes_{x\in A}\C^2$. A state with $h$ holes is given by a function $f$ on $\Lambda^h$ with values $f(X)\in\cS_{\Lambda\setminus X}\otimes\cR$, where the auxiliary space $\cR$ purifies the state. The function $f$ is antisymmetric in the list $X=(x_1,\dots,x_h)$, it vanishes if two entries of $X$ coincide, and $\sum_X\norm{f(X)}^2=1$. We fix the position $i$ of one hole in the list and write $X=(\hat X;x)$, where $x=x_i$ and $\hat X$ is the list of the other holes. If $x,y\notin\hat X$ are nearest neighbors, let
$U_{yx}:\cS_{\Lambda\setminus(\hat X;x)}\to\cS_{\Lambda\setminus(\hat X;y)}$ be the unitary that moves the spin at $y$ to $x$. Then $\langle K\rangle=\sum_{i=1}^h\cK_i$ with
\begin{equation}\label{eq:kinetic}
 \cK_i=\sum_{\hat X}\sum_{\langle x,y\rangle}\norm{f(\hat X;y)-U_{yx}f(\hat X;x)}^2 .
\end{equation}
If $y\in\hat X$, the term means $\norm{f(\hat X;x)}^2$, and similarly if $x\in\hat X$. By antisymmetry all $\cK_i$ are equal. We write $k=\langle K\rangle$, and $p_x$ for the projection onto the event that there is a hole at $x$, so that $\sum_x\langle p_x\rangle=h$. We set $P_{xy}f(X)=0$ if $x\in X$ or $y\in X$. Distances in $\Lambda$ are measured in the maximum norm.

\begin{lemma}\label{lem:loops}
Let $b\ge1$ and $L\ge Cb$, and let $v\ne v'$ be nonzero vectors in $[-b,b]^d\cap\Z^d$. Then
\[
 \sum_{\hat X}\sum_x\norm{P_{x+v,x+v'}f(\hat X;x)}^2\le Cb^2\,\cK_i .
\]
\end{lemma}
\begin{proof}
This is the argument of \cite[Lemmas 3.1 and 7.2]{G}. For distinct sites $x$, $p=x+v$, $q=x+v'$ there is a closed walk of the hole that starts at $x$, has length at most $Cb$, and has the following effect on the other spins: it permutes three of them cyclically, among them those at $p$ and $q$, and brings all others back. To find it, fix a shortest lattice path from $p$ to $q$. It has length at most $Cb$. The hole goes to the second site of this path, avoiding $p$ and $q$, and exchanges its place with the spin from $p$. Then it goes to the next site of the path, avoiding this spin and $q$, and so on, until the spin from $p$ is a neighbor of $q$. If $p$ and $q$ are neighbors, this part is left out. The first approach takes at most $Cb$ steps and the others a bounded number, because $\Z^d$ without two sites is connected with detours of bounded length. Then the hole goes, avoiding these two spins, to another corner of a unit square that contains them, walks around the square once, and finally goes back the way it came. The walk around the square permutes the three spins at its other corners cyclically, and the walk back undoes everything else. We choose the walk depending only on $v$ and $v'$.

We place fixed dummy spins at the sites of $\hat X$ and extend $f$ by zero to $x\in\hat X$. Let $W$ be the unitary of the closed walk on the spins at all sites except $x$, so that $W$ always permutes three spins $\frac12$. For three spins $\frac12$, a vector that is invariant under a cyclic permutation is totally symmetric, and the other eigenvalues of the permutation have distance $\sqrt3$ from $1$. Since $P_{pq}$ vanishes on totally symmetric vectors, $\norm{P_{pq}f(\hat X;x)}^2\le\frac13\norm{(1-W)f(\hat X;x)}^2$. By the triangle inequality and the Cauchy--Schwarz inequality the right side is at most $Cb$ times the sum of the squares $\norm{f(\hat X;z')-U_{z'z}f(\hat X;z)}^2$ over the steps $(z,z')$ of the walk. A step into $\hat X$ contributes $\norm{f(\hat X;z)}^2$, which is the term in \eqref{eq:kinetic}. If $p$ or $q$ lies in $\hat X$, the left side is zero. The walks for different $x$ are translates of each other, so for every step number the sum over $x$ is at most $2\cK_i$, after summation over $\hat X$. There are at most $Cb$ steps.
\end{proof}

\begin{lemma}\label{lem:twoholes}
Let $b\ge1$ and $L\ge Cb$. Then
\[
 \sum_X\#\{i:\ \text{some }x_{i'},\ i'\ne i,\text{ has distance at most }b\text{ from }x_i\}\,\norm{f(X)}^2\le Cb^2k .
\]
\end{lemma}
\begin{proof}
By \cite[Lemma 2.1]{G} the kinetic energy inside a box with sides between $s$ and $2s$, with a free boundary, is at least $cs^{-2}m$ if the box contains $m\ge2$ holes. We apply this with $s=4b$ to a bounded number of partitions of $\Lambda$ into boxes, chosen such that any two sites of distance at most $b$ lie in a common box of one of them.
\end{proof}

\section{Directions and flipped spins}\label{sec:labels}

Let $A$ be a finite set of $n$ sites. We write $\Sb=\Sb_A$ for the total spin in $\cS_A$ and $P_j$ for the projection onto total spin $j$. For a unit vector $\chi\in\C^2$ let $\chi^\perp$ be a unit vector orthogonal to $\chi$. For $B\subset A$ let $\chi_B\in\cS_A$ be the product vector with $\chi^\perp$ at the sites of $B$ and $\chi$ at the others. Let $\boldsymbol n_\chi\in\R^3$ be the unit vector with $\boldsymbol\sigma\cdot\boldsymbol n_\chi\,\chi=\chi$. The vectors $\chi_B$ with $\abs B=\nu$ are an orthonormal basis of the space $\Sb\cdot\boldsymbol n_\chi=\frac n2-\nu$, and we denote the projection onto it by $W_\nu(\chi)$. We write $d\chi$ for the invariant probability measure on the unit vectors modulo phases. For $\nu\le\frac n2$ and $\abs B=\nu$ put
\[
 j=\frac n2-\nu,\qquad b_{\chi,B}=(2j+1)^{1/2}P_j\chi_B .
\]

\begin{lemma}\label{lem:resolution}
$\displaystyle\sum_{\abs B=\nu}\int\kb{b_{\chi,B}}\dd\chi=P_j$ for $j=\frac n2-\nu$, and so $\displaystyle\sum_{\abs B\le n/2}\int\kb{b_{\chi,B}}\dd\chi=1$.
\end{lemma}
\begin{proof}
$P_j$ commutes with $\Sb\cdot\boldsymbol n_\chi$, so the sum over $B$ equals $(2j+1)P_jW_\nu(\chi)$. On the range $V_j\otimes M_j$ of $P_j$, where $V_j$ is the irreducible representation of spin $j$ and $M_j$ a multiplicity space, this is $(2j+1)$ times the projection onto the highest weight vector in the direction $\boldsymbol n_\chi$, tensor the identity. Its integral commutes with rotations and has the trace of the identity on $V_j$.
\end{proof}

\begin{lemma}\label{lem:flip}
Let $j=\frac n2-\nu\ge0$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item For $y\in A$,
$\displaystyle\sum_{\abs B=\nu,\,B\ni y}\int\kb{b_{\chi,B}}\dd\chi\le\frac1{j+1}\sum_{y'\in A\setminus\{y\}}P_{yy'}\,P_j .$
\item For a further spin at a site $s\notin A$,
\[
 (2j+1)\int P_jW_\nu(\chi)\otimes\kb{\chi^\perp}_s\dd\chi\le\Big(\frac1{n+2}+\frac1{j+1}\sum_{y\in A}P_{sy}\Big)P_j .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
In (a) the left side is $(2j+1)\int P_jW_\nu(\chi)\big(\frac12-\Sb_y\cdot\boldsymbol n_\chi\big)W_\nu(\chi)P_j\dd\chi$. By the Wigner--Eckart theorem $P_j\Sb_yP_j=\frac{\Sb_y\cdot\Sb}{j(j+1)}\Sb P_j$, where $\Sb_y\cdot\Sb$ commutes with $\Sb$. On the range of $P_jW_\nu(\chi)$ we have $\Sb\cdot\boldsymbol n_\chi=j$. So the integral is $P_j\big(\frac12-\frac{\Sb_y\cdot\Sb}{j+1}\big)$. For $j=0$ the same is true, since then $P_0\Sb_yP_0=0$ and $\Sb P_0=0$. Moreover
\[
 \Sb_y\cdot\Sb=\frac34+\sum_{y'\ne y}\Big(\frac14-P_{yy'}\Big)=\frac{n+2}4-\sum_{y'\ne y}P_{yy'} ,
\]
and $\frac12-\frac{n+2}{4(j+1)}\le0$ because $j\le\frac n2$. In (b) the integral is $P_j\big(\frac12-\frac{\Sb_s\cdot\Sb}{j+1}\big)$, because $(2j+1)\int\boldsymbol n_\chi P_jW_\nu(\chi)\dd\chi=\frac{\Sb}{j+1}P_j$. Now $\Sb_s\cdot\Sb=\frac n4-\sum_{y\in A}P_{sy}$ and $\frac12-\frac n{4(j+1)}\le\frac12-\frac n{2(n+2)}=\frac1{n+2}$.
\end{proof}

Now let $A,A'$ be disjoint sets with $n,n'$ spins, with total spins $j=\frac n2-\nu$ and $j'=\frac{n'}2-\nu'$. The total spin of $A\cup A'$ is $j+j'-m$ with $0\le m\le2\min(j,j')$. For unit vectors $\chi,\chi'$ let
\[
 t=t(\chi,\chi')=1-\abs{\ip\chi{\chi'}}^2=\tfrac12\big(1-\boldsymbol n_\chi\cdot\boldsymbol n_{\chi'}\big) .
\]

\begin{lemma}\label{lem:angle}
Assume $\min(j,j')\ge1$. The operators
\begin{gather*}
 G_i=(2j+1)(2j'+1)\iint t^i\,P_jW_\nu(\chi)\otimes P_{j'}W_{\nu'}(\chi')\dd\chi\dd\chi'\qquad(i=1,2),\\
 G^\flat=(2j+1)(2j'+1)\iint t\,P_jW_\nu(\chi)\otimes P_{j'}W_{\nu'+1}(\chi')\dd\chi\dd\chi'
\end{gather*}
commute with the total spin of $A\cup A'$, and on the part of the range of $P_j\otimes P_{j'}$ with total spin $j+j'-m$ we have
\[
 G_1\le\frac{C(m+1)}{\min(j,j')},\qquad G_2\le\frac{C(m+1)^2}{\min(j,j')^2},\qquad G^\flat\le\frac{C(m+1)}{\min(j,j')} .
\]
\end{lemma}
\begin{proof}
The operators act trivially on the multiplicity spaces and commute with rotations. So we may replace the ranges of $P_j$ and $P_{j'}$ by $V_j$ and $V_{j'}$, realized as symmetric tensors of $2j$ and $2j'$ vectors in $\C^2$. Then $P_jW_\nu(\chi)$ becomes the projection onto $\chi^{\otimes2j}$. In $V_j\otimes V_{j'}$ every total spin occurs once, so $G_1,G_2,G^\flat$ are numbers on each of them.

Since $(2j+1)\int\boldsymbol n_\chi\kb{\chi^{\otimes 2j}}\dd\chi=\Sb/(j+1)$, on total spin $J=j+j'-m$
\[
 G_1=\frac12\Big(1-\frac{\Sb_A\cdot\Sb_{A'}}{(j+1)(j'+1)}\Big)=\frac{j+j'+1+\frac12m(2j+2j'+1-m)}{2(j+1)(j'+1)}\le\frac{m+1}{\min(j,j')} .
\]
Here we used $2\Sb_A\cdot\Sb_{A'}=J(J+1)-j(j+1)-j'(j'+1)$.

Let $\epsilon$ be the antisymmetric bilinear form on $\C^2$ with $\abs{\epsilon(\chi,\chi')}^2=t(\chi,\chi')$ for unit vectors. Contracting one tensor factor on each side with $\epsilon$ defines a map $E_{j,j'}:V_{j+1/2}\otimes V_{j'+1/2}\to V_j\otimes V_{j'}$ that commutes with rotations, with
$E_{j,j'}\big(\chi^{\otimes(2j+1)}\otimes\chi'^{\otimes(2j'+1)}\big)=\epsilon(\chi,\chi')\,\chi^{\otimes2j}\otimes\chi'^{\otimes2j'}$. By Lemma~\ref{lem:resolution},
\[
 E_{j,j'}E_{j,j'}^*=(2j+2)(2j'+2)\iint t\,\kb{\chi^{\otimes2j}\otimes\chi'^{\otimes2j'}}\dd\chi\dd\chi'=\frac{(2j+2)(2j'+2)}{(2j+1)(2j'+1)}\,G_1 .
\]
On total spin $J$ this is a number $e_{j,j'}(J)\le4G_1\le4(m+1)/\min(j,j')$. In the same way
\[
 G_2\le E_{j,j'}E_{j+\frac12,j'+\frac12}E_{j+\frac12,j'+\frac12}^*E_{j,j'}^*=e_{j,j'}(J)\,e_{j+\frac12,j'+\frac12}(J) ,
\]
and in the second factor $J=(j+\frac12)+(j'+\frac12)-(m+1)$. This proves the bound for $G_2$.

For $G^\flat$, the operator $P_{j'}W_{\nu'+1}(\chi')$ becomes the projection onto the unit vector $\chi'^\flat_{2j'}=(2j')^{-1/2}\sum_i\chi'\otimes\dots\otimes\chi'^\perp\otimes\dots\otimes\chi'$, with $\chi'^\perp$ in the place $i$. From the definition of $E=E_{j,j'}$,
\[
 E\big(\chi^{\otimes(2j+1)}\otimes\chi'^\flat_{2j'+1}\big)=\Big(\frac{2j'}{2j'+1}\Big)^{1/2}\epsilon(\chi,\chi')\,\chi^{\otimes2j}\otimes\chi'^\flat_{2j'}+(2j'+1)^{-1/2}\epsilon(\chi,\chi'^\perp)\,\chi^{\otimes2j}\otimes\chi'^{\otimes2j'} .
\]
We solve for the first vector on the right, square, and integrate. Since $\int\kb{\chi'^\flat_{2j'+1}}\dd\chi'=(2j'+2)^{-1}$ by the same argument as in Lemma~\ref{lem:resolution}, we get $G^\flat\le4\big(EE^*+(2j'+1)^{-1}\big)$.
\end{proof}

\begin{lemma}\label{lem:casimir}
On total spin $\frac n2-\nu$ we have $\sum_{\{y,y'\}\subset A}P_{yy'}=\frac12\nu(n+1-\nu)\ge\frac14n\nu$. In the situation of Lemma~\ref{lem:angle}, on total spin $j+j'-m$ the corresponding sum over pairs in $A\cup A'$ is at least $\frac14(n+n')m$.
\end{lemma}
\begin{proof}
$\sum P_{yy'}=\sum(\frac14-\Sb_y\cdot\Sb_{y'})=\frac{n(n-1)}8-\frac12\big(\Sb^2-\frac{3n}4\big)$, and $\nu\le\frac n2$. For $A\cup A'$ apply this with $\nu+\nu'+m$ in place of $\nu$.
\end{proof}

The last lemma describes what happens if a spin is added. For a set $A$ of $n$ spins and a further spin at $s$, let $P_{j\pm1/2}$ be the projections onto total spin $j\pm\frac12$ in $A\cup\{s\}$, and let $\Sb^\pm$ be the raising and lowering operators for the direction $\boldsymbol n_\chi$, with $\Sb_s^-\chi=\chi^\perp$.

\begin{lemma}\label{lem:adding}
Let $B\subset A$, $\abs B=\nu$, $j=\frac n2-\nu\ge\frac12$, $v_B=P_{j+1}\chi_B$ and $u_B=(2j+2)^{-1}\Sb_A^+v_B$. Then
\begin{gather}
 P_{j+\frac12}(\chi_B\otimes\chi)=P_j\chi_B\otimes\chi+\frac1{2j+3}\,v_B\otimes\chi-\frac{2j+2}{2j+3}\,u_B\otimes\chi^\perp,\label{eq:add1}\\
 P_j\chi_B\otimes\chi^\perp=\frac1{2j+1}\,\Sb^-_{A\cup\{s\}}\big(P_j\chi_B\otimes\chi\big)+w_B,\qquad w_B=P_{j-\frac12}\big(P_j\chi_B\otimes\chi^\perp\big),\label{eq:add2}\\
 \sum_{\abs B=\nu}\kb{v_B}=P_{j+1}W_\nu(\chi),\qquad \sum_{\abs B=\nu}\kb{u_B}=\frac1{2j+2}\,P_{j+1}W_{\nu-1}(\chi).\label{eq:add3}
\end{gather}
For $\nu=0$ we have $P_{j+1}=0$ and $v_B=u_B=0$, and we put $W_{-1}(\chi)=0$.
\end{lemma}
\begin{proof}
The vector $\chi_B\otimes\chi$ has weight $j+\frac12$. Write $\chi_B=\sum_{i\ge0}P_{j+i}\chi_B$. The vector $P_j\chi_B\otimes\chi$ is annihilated by the raising operator of $A\cup\{s\}$, so it has total spin $j+\frac12$. For $i\ge2$ the possible total spins of $P_{j+i}\chi_B\otimes\chi$ are larger than $j+\frac12$. For $i=1$ we have $v_B=\Sb_A^-u_B$ and $\norm{v_B}^2=(2j+2)\norm{u_B}^2$, and in the span of $v_B\otimes\chi$ and $u_B\otimes\chi^\perp$ the vectors of total spin $j+\frac12$ are the multiples of $v_B\otimes\chi-(2j+2)u_B\otimes\chi^\perp$, which is annihilated by the raising operator. Projection onto it gives \eqref{eq:add1}. The vector $P_j\chi_B\otimes\chi^\perp$ has weight $j-\frac12$ and a component in total spin $j+\frac12$ that is a multiple of $\Sb^-(P_j\chi_B\otimes\chi)$. The factor is found by taking the inner product, and this gives \eqref{eq:add2}. The first formula in \eqref{eq:add3} holds because the $\chi_B$ are an orthonormal basis of the range of $W_\nu(\chi)$, and $\Sb_A^+P_{j+1}W_\nu(\chi)\Sb_A^-=(2j+2)P_{j+1}W_{\nu-1}(\chi)$ gives the second.
\end{proof}

\section{From the many-body problem to one hole on a line}\label{sec:reduction}

\subsection{Cells and labels}
Let $l\ge2$ be an integer and $L\ge Cl$. We divide each coordinate circle $\Z/L\Z$ into intervals with lengths between $l$ and $2l$. The products of these intervals are the \emph{cells}. We may translate this partition, and we shall average over the translations. Two cells are neighbors if a bond connects them. Such a bond is a \emph{wall bond}. On a line parallel to an axis, the left ends of different wall bonds have distance at least $l$. A cell and its neighbors lie within distance $4l$ of every site of the cell.

A \emph{label} $\omega=(\chi_D,B_D)_D$ consists of a unit vector $\chi_D$, modulo phases, and a set $B_D\subset D$ for every cell $D$. We fix a measurable choice of the phases of $\chi_D$ and $\chi_D^\perp$. We write $\int d\omega$ for the integral over all $\chi_D$ and the sum over all $B_D$. For a label $\omega$ and a list $X$ of holes let
\[
 f_\omega(X)=\Big\langle\bigotimes_Db_{\chi_D,B_D},\,f(X)\Big\rangle\in\cR ,
\]
where $b_{\chi_D,B_D}$ is defined with the set $A=D\setminus X$, if $B_D\subset D\setminus X$ and $\abs{B_D}\le\frac12\abs{D\setminus X}$ for all $D$. Otherwise $f_\omega(X)=0$. By Lemma~\ref{lem:resolution}
\begin{equation}\label{eq:norm}
 \int\norm{f_\omega(X)}^2\dd\omega=\norm{f(X)}^2 .
\end{equation}
\emph{For fixed $\omega$, the function $f_\omega$ on $\Lambda^h$ is antisymmetric, and its values lie in the fixed space $\cR$.}

\subsection{Three classes of bonds}
Let $0<\kappa\le\frac12$. Fix a label $\omega$ and the positions $\hat X$ of all holes but one. We divide the bonds $\langle x,y\rangle$ into three classes.
\begin{itemize}[leftmargin=1.4em]
\item A bond inside a cell $D$ is \emph{free} if $x,y\notin B_D$.
\item A wall bond with $x\in D$, $y\in D'$ is \emph{weak} if $x\notin B_D$, $y\notin B_{D'}$, no hole of $\hat X$ lies in $D\cup D'$, $\abs{B_D}\le\frac18\abs D$, $\abs{B_{D'}}\le\frac18\abs{D'}$, and $t(\chi_D,\chi_{D'})\le\kappa^2$.
\item All other bonds are \emph{dropped}.
\end{itemize}
For a wall bond with $x\in D$, $y=x+e_a\in D'$ let $\pi_{xy}=\ip{\chi_D}{\chi_{D'}}/\abs{\ip{\chi_D}{\chi_{D'}}}$, with $\pi_{xy}=1$ if the inner product is zero. For bonds inside a cell $\pi_{xy}=1$. The phases $\pi_{xy}$ depend on $\omega$ only. For functions $g$ on $\Lambda$ let
\[
 (D^\omega_ag)(x)=g(x+e_a)-\pi_{x,x+e_a}g(x),\qquad T^\omega_a=(D_a^\omega)^*D_a^\omega ,
\]
for $a=1,\dots,d$. So $T_a^\omega$ contains \emph{all} bonds in the direction $a$.

We call $x$ \emph{marked}, for given $\omega$ and $\hat X$, if $f_\omega(\hat X;x)\ne0$ and $x$ is an end of a dropped bond.

\begin{proposition}\label{prop:marked}
Let $l\ge C$. Then
\[
 \sum_i\sum_{\hat X}\int\sum_{x\text{ marked}}\norm{f_\omega(\hat X;x)}^2\dd\omega\le C\kappa^{-2}l^2k+C\kappa^{-4}l^{-2d}h .
\]
\end{proposition}
\begin{proof}
Let $x$ be marked and let $D_0$ be its cell. Since $f_\omega(\hat X;x)\neq0$ we have $x\notin B_{D_0}$. So one of the following holds, where $D$ is $D_0$ or a neighbor of $D_0$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item There is a hole of $\hat X$ in $D_0$ or in a neighbor of $D_0$.
\item Not (a), and $\abs{B_D}>\frac18\abs D$ for some $D$.
\item Not (a) or (b), and a nearest neighbor $y$ of $x$ lies in $B_D$, where $D$ is the cell of $y$.
\item Not (a) or (b), and $t(\chi_{D_0},\chi_D)>\kappa^2$ for some $D\ne D_0$.
\end{enumerate}
The contribution of (a) is at most $Cl^2k$ by \eqref{eq:norm} and Lemma~\ref{lem:twoholes} with $b=4l$. In the other cases $A=D\setminus(\hat X;x)$ has $n\ge\abs D-1$ spins.

In case (b) the integral over the labels gives, by Lemma~\ref{lem:resolution}, the projection onto $\nu>\frac18\abs D$ in $A$. By Lemma~\ref{lem:casimir} it is at most $Cl^{-2d}\sum_{\{p,q\}\subset A}P_{pq}$. In case (c), $j+1\ge cl^d$, and Lemma~\ref{lem:flip}(a) gives at most $Cl^{-d}\sum_{p\in A\setminus\{y\}}P_{yp}$. In case (d) let $A_0$ be the set of spins in $D_0$, with total spin $j_0$, and let $j_0+j-m$ be the total spin of $A_0\cup A$. Here $\min(j_0,j)\ge cl^d$. On $m\ge1$ we use $\one(t>\kappa^2)\le\kappa^{-2}t$, and on $m=0$ we use $\one(t>\kappa^2)\le\kappa^{-4}t^2$. By Lemma~\ref{lem:angle} the integral over the labels is at most
\[
 C\kappa^{-2}l^{-d}m+C\kappa^{-4}l^{-2d}\le C\kappa^{-2}l^{-2d}\sum_{\{p,q\}\subset A_0\cup A}P_{pq}+C\kappa^{-4}l^{-2d} ,
\]
where the last step is Lemma~\ref{lem:casimir}.

All sites $p,q,y$ that occur here have distance at most $4l$ from $x$. For a fixed pair of offsets, the sum over $\hat X$ and $x$ is at most $Cl^2\cK_i$ by Lemma~\ref{lem:loops}. In (b) and (d) there are at most $Cl^{2d}$ pairs of offsets, and in (c) at most $Cl^d$. We sum over $i$.
\end{proof}

\begin{proposition}\label{prop:walls}
Let $l\ge C$, and let $0<w\le1$. For every $\hat X$ and every bond $\langle x,y\rangle$ with $y=x+e_a$
\begin{multline*}
 \norm{f(\hat X;y)-U_{yx}f(\hat X;x)}^2\\
 \ge\int\Big[\one_{\rm free}\norm{(D^\omega_af_\omega(\hat X;\cdot))(x)}^2+\one_{\rm weak}\,w\Big(\tfrac12\norm{(D^\omega_af_\omega(\hat X;\cdot))(x)}^2-\norm{r_\omega(\hat X;x,y)}^2\Big)\Big]\dd\omega ,
\end{multline*}
where the errors $r_\omega$, averaged over all translations of the partition into cells, satisfy
\begin{equation}\label{eq:wallerror}
 \sum_i\sum_{\hat X}\sum_{\langle x,y\rangle}\int\one_{\rm weak}\norm{r_\omega(\hat X;x,y)}^2\dd\omega\le\frac Cl\Big[(\kappa^2+l^{-d})\,l^2k+l^{-2d}h\Big] .
\end{equation}
If $x\in\hat X$ or $y\in\hat X$, the left side of the first inequality is understood as in \eqref{eq:kinetic}.
\end{proposition}
\begin{proof}
Let first $\langle x,y\rangle$ be a bond inside a cell $D$. If $y\in\hat X$, the left side is $\norm{f(\hat X;x)}^2$, the bond has $f_\omega(\hat X;y)=0$, and the claim follows from \eqref{eq:norm}. The case $x\in\hat X$ is the same. If $x,y\notin\hat X$ and $x,y\notin B_D$, then $U_{yx}$ maps the vector $\bigotimes b_{\chi,B}$ that belongs to $(\hat X;x)$ to the one that belongs to $(\hat X;y)$, because it only renames a site and $P_j$ commutes with permutations. So $\langle\bigotimes b_{\chi,B},f(\hat X;y)-U_{yx}f(\hat X;x)\rangle=f_\omega(\hat X;y)-f_\omega(\hat X;x)$, and the claim follows from Lemma~\ref{lem:resolution}.

Now let $x\in D$, $y\in D'$ be the ends of a wall bond. If $x$ or $y$ is in $\hat X$, the bond is dropped for every $\omega$. Otherwise let $\Phi=f(\hat X;y)$ and $\Psi=f(\hat X;x)$, and let $\beta_\omega$ be the vector $\bigotimes b_{\chi,B}$ that belongs to $(\hat X;y)$. We integrate only over labels for which the bond is weak. Then Lemma~\ref{lem:resolution} and the inequality $\norm{u-v}^2\ge\frac12\norm u^2-\norm v^2$ show that the first claim holds with
\begin{equation}\label{eq:r}
 r_\omega=\ip{\beta_\omega}{U_{yx}\Psi}-\pi_{xy}f_\omega(\hat X;x) .
\end{equation}

\emph{The error.} Let $A=D\setminus\{x\}$, $A'=D'\setminus\{y\}$, and let $s$ be the spin that moves. If the hole is at $x$, the spin $s$ belongs to $D'$, and if the hole is at $y$, it belongs to $D$. We write $\chi=\chi_D$, $B=B_D$, $\chi'=\chi_{D'}$, $B'=B_{D'}$, and $j=\frac12\abs A-\abs B$, $j'=\frac12\abs{A'}-\abs{B'}$. Both are at least $cl^d$ and at most $Cl^d$. We suppress the other cells. Then
\begin{align*}
 f_\omega(\hat X;x)&=\big((2j+1)(2j'+2)\big)^{1/2}\ip{P_j\chi_B\otimes P_{j'+\frac12}(\chi'_{B'}\otimes\chi'_s)}{\Psi},\\
 \ip{\beta_\omega}{U_{yx}\Psi}&=\big((2j+2)(2j'+1)\big)^{1/2}\ip{P_{j+\frac12}(\chi_B\otimes\chi_s)\otimes P_{j'}\chi'_{B'}}{\Psi} .
\end{align*}
We use \eqref{eq:add1} for $\chi_B\otimes\chi_s$. In the main term $P_j\chi_B\otimes\chi_s\otimes P_{j'}\chi'_{B'}$ we insert $\chi=\ip{\chi'}\chi\chi'+\ip{\chi'^\perp}\chi\chi'^\perp$, and then \eqref{eq:add1} and \eqref{eq:add2} for the primed cell. With $v'_{B'},u'_{B'},w'_{B'}$ defined for $A'$ as in Lemma~\ref{lem:adding}, this gives
\[
 \ip{\beta_\omega}{U_{yx}\Psi}=\ip\chi{\chi'}\Big(\frac{(2j+2)(2j'+1)}{(2j+1)(2j'+2)}\Big)^{1/2}f_\omega(\hat X;x)+\text{ six terms},
\]
and the six terms are, up to factors of absolute value at most $1$, the inner products of $\big((2j+2)(2j'+1)\big)^{1/2}\Psi$ with
\begin{align*}
 \Psi_1&=\tfrac1{2j+3}\,v_B\otimes\chi_s\otimes P_{j'}\chi'_{B'},&
 \Psi_2&=u_B\otimes\chi_s^\perp\otimes P_{j'}\chi'_{B'},\\
 \Psi_3&=\tfrac1{2j'+3}\,P_j\chi_B\otimes v'_{B'}\otimes\chi'_s,&
 \Psi_4&=P_j\chi_B\otimes u'_{B'}\otimes\chi'^\perp_s,\\
 \Psi_5&=t^{1/2}\,P_j\chi_B\otimes w'_{B'},&
 \Psi_6&=\tfrac{t^{1/2}}{2j'+1}\,P_j\chi_B\otimes\Sb^-_{A'\cup\{s\}}\big(P_{j'}\chi'_{B'}\otimes\chi'_s\big) .
\end{align*}
The first factor differs from $\pi_{xy}$ by at most $C(t+l^{-d})$, since $1-\abs{\ip\chi{\chi'}}\le t$. So
\begin{equation}\label{eq:rbound}
 \norm{r_\omega}^2\le C(t^2+l^{-2d})\norm{f_\omega(\hat X;x)}^2+Cl^{2d}\sum_{i=1}^6\norm{\ip{\Psi_i}\Psi}^2 .
\end{equation}

We integrate over $\chi,\chi'$ with $t\le\kappa^2$ and sum over $B,B'$. Let $j+j'+\frac12-m$ be the total spin of all spins in $D\cup D'$, when the total spins of $A$ and of $A'\cup\{s\}$ are $j$ and $j'+\frac12$. We write $\Sigma_1=\sum_{p\in A\cup A'}P_{sp}$ and $\Sigma_2=\sum_{\{p,q\}\subset A\cup A'\cup\{s\}}P_{pq}$. By Lemma~\ref{lem:casimir}, $m\le Cl^{-d}\Sigma_2$. All bounds below are bounds for the operators of which we take the expectation in $\Psi$. They are first obtained for fixed total spins of $A$, $A'$ or $A'\cup\{s\}$. The projections onto different values of these spins are orthogonal and commute with $\Sigma_2$ and with the partial sum of the $P_{sp}$ that Lemma~\ref{lem:flip} gives for the term in question. So the bounds can be added, and after that we enlarge each partial sum to $\Sigma_1$. The vectors below are not normalized.
\begin{itemize}[leftmargin=1.4em]
\item The term with $t^2$: on $m\ge1$ we use $t^2\le\kappa^2t$ and the bound for $G_1$ in Lemma~\ref{lem:angle}, on $m=0$ the bound for $G_2$. This gives at most $C\kappa^2l^{-d}m+Cl^{-2d}$. The term with $l^{-2d}$ gives at most $Cl^{-2d}$.
\item $\Psi_1$ and $\Psi_3$: as in Lemma~\ref{lem:resolution}, $\int P_{j+1}W_\nu(\chi)\dd\chi=(2j+3)^{-1}P_{j+1}$. With \eqref{eq:add3} we get at most $Cl^{-2d}$.
\item $\Psi_2$ and $\Psi_4$: by \eqref{eq:add3} and Lemma~\ref{lem:flip}(b), applied to total spin $j+1$ in $A$ and $j'+1$ in $A'$, at most $Cl^{-d}\big(l^{-d}+l^{-d}\Sigma_1\big)$.
\item $\Psi_5$: here $t\le\kappa^2$. With $v=P_{j'}\chi'_{B'}\otimes\chi'^\perp_s$ and $\nu'=\abs{B'}$, the sum of $\kb v$ over $B'$ is $P_{j'}W_{\nu'}(\chi')\otimes\kb{\chi'^\perp}_s$. This is at most the sum of $\kb{\chi'_{B''}}$ over the subsets $B''\ni s$ of $A'\cup\{s\}$ with $\nu'+1$ elements. Since $w'_{B'}=P_{j'-1/2}v$, we multiply this inequality from both sides by the projection $P_{j'-1/2}$ for the set $A'\cup\{s\}$. Then Lemma~\ref{lem:flip}(a) for this set and total spin $j'-\frac12$ gives at most $C\kappa^2l^{-d}\Sigma_1$.
\item $\Psi_6$: the vectors $v=P_{j'}\chi'_{B'}\otimes\chi'_s$ are annihilated by the raising operator. The sum of $\kb v$ over $B'$ is the projection $P_{j'}W_{\nu'}(\chi')\otimes\kb{\chi'}_s$, which is at most $P_{j'+1/2}W_{\nu'}(\chi')$ in $A'\cup\{s\}$. Since $\Sb^-P_{j'+1/2}W_{\nu'}(\chi')\Sb^+=(2j'+1)P_{j'+1/2}W_{\nu'+1}(\chi')$, we get at most $Cl^{-d}G^\flat\le Cl^{-2d}(m+1)$ by Lemma~\ref{lem:angle}.
\end{itemize}
Altogether, the integral of $\one_{\rm weak}\norm{r_\omega}^2$ over the labels is at most
\[
 C\Big\langle\Psi,\Big[(\kappa^2+l^{-d})\big(l^{-d}\Sigma_1+l^{-2d}\Sigma_2\big)+l^{-2d}\Big]\Psi\Big\rangle .
\]
We enlarge $\Sigma_1$ and $\Sigma_2$ to sums over all sites within distance $4l$ of $x$. Then the bracket does not depend on the partition any more. For a given bond, the fraction of the translations for which it is a wall bond is at most $1/l$. The sum over $\hat X$ and $x$ is bounded by Lemma~\ref{lem:loops}, with the offset $e_a$ for the spin $s$, which sits at $y$. This proves \eqref{eq:wallerror}.
\end{proof}

\section{Weak and missing bonds on a line}\label{sec:line}

In Sections~\ref{sec:line} to~\ref{sec:general} the letter $\delta$ denotes a small parameter and not the hole density. For $\Lambda_0>0$ let
\[
 \varphi(t)=\frac{\Lambda_0t}{\Lambda_0+t}\qquad(t\ge0).
\]
For an operator $D$ between Hilbert spaces
\begin{equation}\label{eq:min}
 \ip g{\varphi(D^*D)g}=\min_h\big(\norm{Dh}^2+\Lambda_0\norm{g-h}^2\big),
\end{equation}
where the minimum is attained at $h=\Lambda_0(D^*D+\Lambda_0)^{-1}g$, so that $\norm h\le\norm g$.

Let $\Gamma$ be $\Z$ or a cycle $\Z/L\Z$, with a phase $\pi_n$, $\abs{\pi_n}=1$, on each bond $(n,n+1)$, and let $(Dg)(n)=g(n+1)-\pi_ng(n)$ for functions $g\in\ell^2(\Gamma)$ with values in a Hilbert space. The bonds are divided into free, weak and dropped bonds.

\begin{proposition}\label{prop:line}
There is a universal constant $C_0$ with the following property. Let $0<\delta<\frac18$, $l\ge2$, $0<w\le1$, $\beta>0$. Assume that the left ends of different weak bonds have distance at least $l$, that $L\ge4l$ if $\Gamma$ is a cycle, and that
\begin{equation}\label{eq:conditions}
 wl\ge\frac{C_0}{\delta^2},\qquad\Lambda_0l^2\le1,\qquad\beta\ge\frac{C_0}{\delta^2}\Lambda_0^{1/2}.
\end{equation}
Then for every $g\in\ell^2(\Gamma)$, and for \emph{every} set of dropped bonds,
\[
 \sum_{\rm free}\norm{(Dg)(n)}^2+w\sum_{\rm weak}\norm{(Dg)(n)}^2+\beta\sum_{n}{}^{'}\norm{g(n)}^2\ge(1-C_0\delta)\,\ip g{\varphi(D^*D)g} ,
\]
where $\sum'$ runs over the sites that are ends of dropped bonds.
\end{proposition}
\begin{proof}
Let $\mathcal E$ be the left side. We construct $h$ and use \eqref{eq:min}. On any proper interval of $\Gamma$, and on a cycle after one bond is taken out, the phases can be removed by multiplying $g$ with phases. All modifications of $g$ below take place in such sets, and we write the formulas for $\pi_n=1$.

\emph{Step 1, weak bonds.} Let $\ell=\lfloor l/2\rfloor$. For a weak bond $b=(n,n+1)$ let $J_b=g(n+1)-g(n)$, and let
\[
 r_b(n-i)=\tfrac12\Big(1-\frac i\ell\Big)J_b,\qquad r_b(n+1+i)=-\tfrac12\Big(1-\frac i\ell\Big)J_b\qquad(0\le i\le\ell),
\]
and $r_b=0$ elsewhere. If there is a dropped bond among the bonds to the left of $n$ up to $n-\ell$, we replace $r_b$ by $0$ on the far side of the first one, and similarly to the right. The sets where the functions $r_b$ are not zero are disjoint, because $2\ell\le l$. Let $g_1=g+\sum_br_b$. Then $Dg_1=0$ on the weak bonds. On a free bond at most two of the functions $r_b$ have a nonzero difference, of size at most $\norm{J_b}/(2\ell)$, and each $r_b$ has at most $2\ell$ such bonds. Hence
\begin{align*}
 \sum_{\rm free}\norm{Dg_1}^2&\le(1+\delta)\sum_{\rm free}\norm{Dg}^2+\frac C{\delta l}\sum_b\norm{J_b}^2,&
 \Lambda_0\norm{g_1-g}^2&\le C\Lambda_0l\sum_b\norm{J_b}^2 .
\end{align*}
Since $\Lambda_0l\le1/l$ and $wl\ge C_0/\delta^2$, the terms with $J_b$ are at most $C\delta/C_0\cdot w\sum_b\norm{J_b}^2\le(C\delta/C_0)\,\mathcal E$. Each $r_b$ changes $g$ in at most two sites that are ends of dropped bonds, by at most $\frac12\norm{J_b}$. If $\sum^{\rm e}$ denotes the sum over the ends of the dropped bonds, then
\begin{equation}\label{eq:ends}
 \sum{}^{\rm e}\,\norm{g_1(n)}^2\le2\sum{}^{\rm e}\,\norm{g(n)}^2+C\sum_b\norm{J_b}^2\le C\big(\beta^{-1}+w^{-1}\big)\mathcal E .
\end{equation}

\emph{Step 2, dropped bonds.} If there are none, let $h=g_1$. Otherwise the dropped bonds cut $\Gamma$ into segments. Let $s$ be the smallest integer with $s\ge\Lambda_0^{-1/2}$. On a finite segment $\{a,\dots,a'\}$ with $a'-a\le2s$ let $h=g_1-g_2$, where $g_2$ is the linear interpolation between $g_1(a)$ and $g_1(a')$, and $h=0$ if $a=a'$. For $a<a'$ we have
\[
 \sum_{n=a}^{a'-1}\norm{(Dh)(n)}^2=\sum_{n=a}^{a'-1}\norm{(Dg_1)(n)}^2-\frac{\norm{g_1(a')-g_1(a)}^2}{a'-a} .
\]
On a longer or infinite segment we subtract from $g_1$ at each finite end $a$ a function that has the value $g_1(a)$ at $a$ and goes linearly to $0$ over $s$ sites. In all cases $h=0$ at the ends of dropped bonds, so $Dh=0$ on dropped bonds. Since $Dg_1=0$ on weak bonds, we get
\[
 \norm{Dh}^2\le(1+\delta)\sum_{\rm free}\norm{Dg_1}^2+\frac C{\delta s}\sum{}^{\rm e}\norm{g_1(n)}^2,\qquad
 \Lambda_0\norm{g_1-h}^2\le C\Lambda_0s\sum{}^{\rm e}\norm{g_1(n)}^2 .
\]
Here $s^{-1}\le\Lambda_0^{1/2}$ and $\Lambda_0s\le2\Lambda_0^{1/2}$, because $\Lambda_0\le1$. By \eqref{eq:ends} the terms with $\sum^{\rm e}$ are at most $C\delta^{-1}\Lambda_0^{1/2}(\beta^{-1}+w^{-1})\mathcal E$. By \eqref{eq:conditions} we have $\beta^{-1}\Lambda_0^{1/2}\le\delta^2/C_0$ and $w^{-1}\Lambda_0^{1/2}\le\delta^2l\Lambda_0^{1/2}/C_0\le\delta^2/C_0$. So they are at most $(C\delta/C_0)\,\mathcal E$. Together
\[
 \norm{Dh}^2+\Lambda_0\norm{g-h}^2\le\norm{Dh}^2+2\Lambda_0\norm{g-g_1}^2+2\Lambda_0\norm{g_1-h}^2\le(1+C\delta)\,\mathcal E ,
\]
and the claim follows from \eqref{eq:min}, if $C_0$ is large enough.
\end{proof}

\section{A trace inequality with arbitrary phases}\label{sec:trace}

We now consider $\Z^d$, for any $d\ge1$. On every bond $(x,x+e_a)$ let a phase $\pi_{x,a}$ be given, and let $T_a=D_a^*D_a$ with $(D_ag)(x)=g(x+e_a)-\pi_{x,a}g(x)$. Let
\[
 L_{\gamma,d}=\frac{\Gamma(\gamma+1)}{(4\pi)^{d/2}\,\Gamma(\gamma+1+\frac d2)}
\]
be the classical Lieb--Thirring constant.

\begin{theorem}\label{thm:trace}
For every $d$ there are constants $C,c>0$ such that the following holds for $0<\delta<\frac18$ and $\Lambda_0>0$. Let $V$ be a bounded real function on $\Z^d$ such that $V_+$ has finite support and $V\le q$, where $0<q\le c\delta^2$ and $q\le c\delta^2\Lambda_0$. Then, for arbitrary phases,
\begin{equation}\label{eq:trace}
 \Tr\Big(\sum_{a=1}^d\varphi(T_a)-V\Big)_-^{3/2}\le(1+C\delta)\,L_{\frac32,d}\sum_xV(x)_+^{\frac{3+d}2} .
\end{equation}
\end{theorem}
\begin{proof}
\emph{Step 1, one dimension with operator values.} Let $\cG$ be a separable Hilbert space, let $Q(n)$, $n\in\Z$, be operators on $\cG$ with $0\le Q(n)\le q$, let $(Dg)(n)=g(n+1)-g(n)$ for $g\in\ell^2(\Z;\cG)$, and $H=\varphi(D^*D)-Q$. We claim that
\begin{equation}\label{eq:one}
 \Tr H_-^{3/2}\le(1+C\delta)\,\frac3{16}\sum_n\Tr Q(n)^2 .
\end{equation}
We may assume that the right side is finite. Let $\jmath=(1+D^*D/\Lambda_0)^{-1/2}$. Then $0\le\jmath\le1$, $\varphi(D^*D)=\jmath D^*D\jmath$, and $(1-\jmath)^2\le1-\jmath^2=\varphi(D^*D)/\Lambda_0$. Since $0\le Q\le q$,
\[
 \ip g{Qg}\le(1+\delta)\ip{\jmath g}{Q\jmath g}+\Big(1+\frac1\delta\Big)q\norm{(1-\jmath)g}^2\le(1+\delta)\ip{\jmath g}{Q\jmath g}+\frac{2q}{\delta\Lambda_0}\ip g{\varphi(D^*D)g} .
\]
So $H\ge\jmath B\jmath$ with $B=(1-C\delta)D^*D-(1+\delta)Q$. Since $\jmath$ is a contraction, $H\ge-\jmath B_-\jmath$, and by the variational principle the negative eigenvalues of $H$ are in absolute value at most those of $B$. Hence $\Tr H_-^{3/2}\le\Tr B_-^{3/2}$.

For $g\in\ell^2(\Z;\cG)$ let $\hat g$ be the piecewise linear function on $\R$ with $\hat g(n)=g(n)$, and let $\hat Q(z)=Q(n)$ for $\abs{z-n}<\frac12$. Then $\norm{\hat g'}=\norm{Dg}$ and $\norm{\hat g}\le\norm g$. For $\abs{z-n}<\frac12$ the difference $\hat g(z)-g(n)$ is at most $\frac12\norm{\hat g'(z)}$, and as before
$\ip g{Qg}\le(1+\delta)\ip{\hat g}{\hat Q\hat g}+\frac q\delta\norm{\hat g'}^2$. So the form of $B$ in $g$ is at least that of $\hat B=(1-C\delta)\big(-\frac{d^2}{dz^2}\big)-(1+C\delta)\hat Q$ in $\hat g$, and $g\mapsto\hat g$ is a contraction. Hence $\Tr B_-^{3/2}\le\Tr\hat B_-^{3/2}$. The theorem of Laptev and Weidl for potentials whose values are Hilbert--Schmidt operators, in one dimension \cite[Theorem 2.1]{LW}, says that $\Tr\big(-\frac{d^2}{dz^2}-\hat Q\big)_-^{3/2}\le\frac3{16}\int\Tr\hat Q(z)^2\dd z$. This proves \eqref{eq:one}.

\emph{Step 2, induction over the dimension.} For $d=1$ the phases can be removed, $\varphi(T_1)-V\ge\varphi(T_1)-V_+$, and \eqref{eq:trace} is \eqref{eq:one} with $\cG=\C$, since $L_{3/2,1}=\frac3{16}$. Let $d\ge2$. On each line in the direction $e_1$ we remove the phases of the bonds in this direction, which changes the phases in the other directions. Then $T_1$ acts only on the coordinate $x_1$. For fixed $x_1$ the operators $T_2,\dots,T_d$ act on $\cG=\ell^2(\Z^{d-1})$. Let $Q(x_1)$ be the negative part of $\sum_{a\ge2}\varphi(T_a)-V(x_1,\cdot)$ on this space. Since $\varphi\ge0$ and $V\le q$, we have $0\le Q(x_1)\le q$. By \eqref{eq:one}
\[
 \Tr\Big(\sum_{a=1}^d\varphi(T_a)-V\Big)_-^{3/2}\le(1+C\delta)\frac3{16}\sum_{x_1}\Tr\Big(\sum_{a=2}^d\varphi(T_a)-V(x_1,\cdot)\Big)_-^2 .
\]
For real $E$ we have $E_-^2=c_1\int_0^\infty t^{-1/2}(E+t)_-^{3/2}\dd t$ with a constant $c_1$. We apply the theorem in dimension $d-1$ with $V-t\le q$ in place of $V$ and integrate over $t$. This bounds the trace on the right by $(1+C\delta)L_{2,d-1}\sum_{x'}V(x_1,x')_+^{2+(d-1)/2}$, because $L_{2,d-1}$ arises from $L_{3/2,d-1}$ by the same integral. Finally $L_{\frac32,1}L_{2,d-1}=L_{\frac32,d}$.
\end{proof}

\begin{corollary}\label{cor:trace}
Let $\Omega\subset\Z^d$ be finite, $V:\Omega\to\R$, $\sigma>0$ and $V+\sigma\le q$, with $q$ as in Theorem~\ref{thm:trace}. Then for the compression of $\sum_a\varphi(T_a)-V$ to $\ell^2(\Omega)$, where $T_a$ is the operator on $\Z^d$,
\[
 \Tr\Big(\sum_{a}\varphi(T_a)-V\Big)_-\le(1+C\delta)\,\frac2{3\sqrt3}\,\sigma^{-1/2}L_{\frac32,d}\sum_{x\in\Omega}(V(x)+\sigma)_+^{\frac{3+d}2} .
\]
If $V=\mu>0$ is constant and $\sigma=\mu/(d+2)$, the right side is $(1+C\delta)R_dL_{1,d}\,\mu^{1+d/2}\abs\Omega$ with
\begin{gather*}
 R_d=\frac{2(d+2)^{1/2}}{3\sqrt3}\Big(\frac{d+3}{d+2}\Big)^{\frac{d+3}2}\frac{L_{\frac32,d}}{L_{1,d}},\\
 R_2=\frac12\Big(\frac53\Big)^{3/2}=1.0758\ldots,\qquad R_3=\frac{27\pi}{100}\Big(\frac53\Big)^{1/2}=1.0950\ldots
\end{gather*}
\end{corollary}
\begin{proof}
For real $E$ we have $E_-\le\frac2{3\sqrt3}\sigma^{-1/2}(E-\sigma)_-^{3/2}$. By the variational principle, $\Tr(\sum\varphi(T_a)-V-\sigma)_-^{3/2}$ on $\ell^2(\Omega)$ is at most the same trace on $\ell^2(\Z^d)$ with $(V+\sigma)\one_\Omega$ in place of $V+\sigma$. Now use Theorem~\ref{thm:trace}.
\end{proof}

The numbers $R_d$ are those that the theorem of Laptev and Weidl gives in the continuum, see \cite{FH} for $d=2$. By \eqref{eq:theta}, $\theta_d=R_d^{-2/d}$.

\section{The general lower bound}\label{sec:general}

\begin{proposition}\label{prop:general}
Let $d=2$ or $3$, $M_0\ge1$ and $0<\zeta<1$. There are $\varepsilon_0>0$ and $C_1$, depending only on $d$, $M_0$ and $\zeta$, such that the following holds for all $\varepsilon\in(0,\varepsilon_0]$ and all $L\ge C_1/\varepsilon$. Let $\mu,\sigma>0$ with $\mu+\sigma\le M_0\varepsilon^2$, and let $V:\Lambda\to\R$ be a function with $V\le\mu$. Then every state with $h\ge1$ holes satisfies
\begin{equation}\label{eq:general}
 \langle K\rangle+\sum_{x\in\Lambda}\big(\mu-V(x)\big)\langle p_x\rangle\ge(\mu-\zeta\varepsilon^2)\,h-(1+\zeta)\,\frac{2\,\sigma^{-1/2}}{3\sqrt3}\,L_{\frac32,d}\sum_{x\in\Lambda}(V(x)+\sigma)_+^{\frac{3+d}2} .
\end{equation}
\end{proposition}
\begin{proof}
Let $\delta>0$ be small, depending on $\zeta$, $M_0$ and $d$. We put
\[
 \kappa=\delta^2,\qquad \Lambda_0=\frac{M_0\varepsilon^2}{c\,\delta^2},\qquad l=\lceil\varepsilon^{-\lambda}\rceil\ \text{ with }\ \lambda=\frac12\Big(\frac1{d+1}+\frac12\Big),\qquad w=\frac{2C_0}{\delta^2l},
\]
with $c$ from Theorem~\ref{thm:trace} and $C_0$ from Proposition~\ref{prop:line}. Below, $\varepsilon$ is small depending on $\delta$, and $C_\delta$ denotes constants that may depend on $\delta$ and $M_0$. The size $L$ of the torus enters only through the conditions $L\ge Cl$ and $L\ge C_\delta/\varepsilon$. Note that $\frac1{d+1}<\lambda<\frac12$.

\emph{Step 1, one hole.} We write $k=(1-\delta)k+\delta k$, use Proposition~\ref{prop:walls} for the first part and Proposition~\ref{prop:marked} for the second, and choose a translation of the partition for which the left side of \eqref{eq:wallerror} is at most its average. Since $(w/l)\,l^2=C\delta^{-2}$ and $\kappa^2=\delta^4$, we get
\begin{multline*}
 (1+C\delta)\,k\ \ge\ (1-\delta)\sum_i\sum_{\hat X}\int\bigg[\sum_{\rm free}\norm{D^\omega_af_\omega}^2+\frac w2\sum_{\rm weak}\norm{D^\omega_af_\omega}^2+\beta'\sum_{x\text{ marked}}\norm{f_\omega(\hat X;x)}^2\bigg]\dd\omega\\
 -C_\delta\,l^{-2d-2}h ,\qquad \beta'=\frac{c_1\delta\kappa^2}{l^2} .
\end{multline*}
Here $c_1>0$ depends only on $d$, and we used that $l^{-d}\le\kappa^2$ for small $\varepsilon$. The last term is at most $\delta\varepsilon^2h$, because $2(d+1)\lambda>2$. We give each of the $d$ directions the share $\beta=\beta'/d$ of the last term in the bracket, and apply Proposition~\ref{prop:line} on every line to $g=f_\omega(\hat X;\cdot)$, with $\frac w2$ in place of $w$. If $x$ is an end of a dropped bond, then $g(x)=0$ or $x$ is marked. The conditions \eqref{eq:conditions} hold for small $\varepsilon$: the first by the choice of $w$, and the other two because $l^2\Lambda_0^{1/2}\le C_\delta\varepsilon^{1-2\lambda}\to0$. So
\begin{equation}\label{eq:onebody}
 (1+C\delta)\,k\ge(1-C\delta)\int\sum_{a=1}^d\Tr\big(\varphi(T^\omega_a)\,\gamma_\omega\big)\dd\omega-\delta\varepsilon^2h ,
\end{equation}
where $\gamma_\omega$ is the one-particle density matrix of $f_\omega$, that is, the operator on $\ell^2(\Lambda)$ with
\[
 \Tr(A\gamma_\omega)=\sum_i\sum_{\hat X}\sum_{x,y}A(x,y)\,\ip{f_\omega(\hat X;x)}{f_\omega(\hat X;y)} .
\]
\emph{This is the point where the labels are used:} $f_\omega$ is an antisymmetric function on $\Lambda^h$ with values in a fixed Hilbert space, so
\begin{equation}\label{eq:pauli}
 0\le\gamma_\omega\le\norm{f_\omega}^2:=\sum_X\norm{f_\omega(X)}^2 .
\end{equation}
By \eqref{eq:norm}, $\int\norm{f_\omega}^2\dd\omega=1$ and $\int\gamma_\omega(x,x)\dd\omega=\langle p_x\rangle$.

\emph{Step 2, windows.} We need functions $\eta_\alpha\ge0$ on $\Lambda$ with $\sum_\alpha\eta_\alpha^2=1$, each supported in a box $Q_\alpha$ with sides at most $C_\delta/\varepsilon<\frac12L$, such that $\sum_\alpha\abs{\eta_\alpha(x)-\eta_\alpha(y)}^2\le\delta\varepsilon^2$ for all nearest neighbors $x,y$, and such that the average of $\sum_\alpha\one_{Q_\alpha}(x)$ over the translations of the whole family is at most $1+\delta$. To construct them, let $s_1=C_2\,\delta^{-1/2}\varepsilon^{-1}$ and $s_2=C_2\,\delta^{-1}s_1$ with a large constant $C_2$. We divide $\Z/L\Z$ into intervals with lengths between $s_2$ and $2s_2$. There are functions $\zeta_i\ge0$ on $\Z/L\Z$ with $\sum_i\zeta_i^2=1$, such that $\zeta_i$ is supported in the $i$-th interval, enlarged by $s_1$ on both sides, and $\sum_i\abs{\zeta_i(n+1)-\zeta_i(n)}^2\le Cs_1^{-2}$. Near a common end of two intervals they are the cosine and the sine of a function that increases from $0$ to $\frac\pi2$. Let $\eta_\alpha$ be the products of $d$ such functions, one for each coordinate. For neighbors $x,y$ in the direction $e_a$ the sum over $\alpha$ of $\abs{\eta_\alpha(x)-\eta_\alpha(y)}^2$ reduces to the sum over $i$ for the coordinate $a$, which is at most $Cs_1^{-2}\le\delta\varepsilon^2$. A site lies on the average in at most $(1+Cs_1/s_2)^d\le1+\delta$ of the enlarged boxes. Let $g\in\ell^2(\Lambda)$ and let $h_a$ be the function that attains the minimum in \eqref{eq:min} for $D=D_a^\omega$. Then
\[
 \sum_\alpha\Big(\norm{D_a^\omega(\eta_\alpha h_a)}^2+\Lambda_0\norm{\eta_\alpha g-\eta_\alpha h_a}^2\Big)\le\norm{D_a^\omega h_a}^2+\Lambda_0\norm{g-h_a}^2+C\delta\varepsilon^2\norm{h_a}^2 .
\]
This is the usual localization formula for the first term. We regard $Q_\alpha$ as a subset of $\Z^d$ and extend the phases to $\Z^d$ arbitrarily. Since $\eta_\alpha h_a$ is supported in $Q_\alpha$, and $\norm{h_a}\le\norm g$, \eqref{eq:min} gives
\[
 \sum_\alpha\ip{\eta_\alpha g}{\varphi(T_a^{\omega,\alpha})\eta_\alpha g}\le\ip g{\varphi(T_a^\omega)g}+C\delta\varepsilon^2\norm g^2 ,
\]
where $T_a^{\omega,\alpha}$ is the operator on $\ell^2(\Z^d)$. So \eqref{eq:onebody} holds with $\sum_\alpha\Tr\big(\varphi(T^{\omega,\alpha}_a)\eta_\alpha\gamma_\omega\eta_\alpha\big)$ in place of $\Tr(\varphi(T_a^\omega)\gamma_\omega)$, and with $C\delta\varepsilon^2h$ in place of $\delta\varepsilon^2h$.

\emph{Step 3, conclusion.} We add the potential. Since $\mu-V\ge0$,
\begin{align*}
 &(1+C\delta)\Big(k+\sum_x(\mu-V(x))\langle p_x\rangle\Big)\\
 &\qquad\ge(1-C\delta)\int\sum_\alpha\Tr\Big[\Big(\sum_a\varphi(T_a^{\omega,\alpha})+\mu-V\Big)\eta_\alpha\gamma_\omega\eta_\alpha\Big]\dd\omega-C\delta\varepsilon^2h\\
 &\qquad\ge(1-C\delta)\Big(\mu h-\int\norm{f_\omega}^2\sum_\alpha\Tr_{\ell^2(Q_\alpha)}\Big(\sum_a\varphi(T_a^{\omega,\alpha})-V\Big)_-\dd\omega\Big)-C\delta\varepsilon^2h .
\end{align*}
In the last step we used that $\sum_\alpha\Tr\eta_\alpha\gamma_\omega\eta_\alpha=\Tr\gamma_\omega$ and $0\le\eta_\alpha\gamma_\omega\eta_\alpha\le\norm{f_\omega}^2$. By Corollary~\ref{cor:trace}, with $q=M_0\varepsilon^2=c\,\delta^2\Lambda_0$, the trace is at most
$(1+C\delta)\frac2{3\sqrt3}\sigma^{-1/2}L_{3/2,d}\sum_{x\in Q_\alpha}(V(x)+\sigma)_+^{(3+d)/2}$, for every $\omega$. This bound does not depend on $\omega$. We sum over $\alpha$ and choose the translation of the windows, once for all labels, such that the sum over $\alpha$ and $x\in Q_\alpha$ is at most $1+\delta$ times the sum over $x\in\Lambda$. Since $\mu\le M_0\varepsilon^2$, the claim follows if $\delta$ is small enough.
\end{proof}

\section{Proof of the theorems}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:infinite}]
The upper bound is the energy of free spinless fermions on the torus. For the lower bound let $\rho$ be small and $\varepsilon=\rho^{1/d}$. We take $V=\mu$ and $\sigma=\mu/(d+2)$ in Proposition~\ref{prop:general} and divide by $N$. With Corollary~\ref{cor:trace} we get, for every $\mu\le\frac12M_0\varepsilon^2$ and all small $\rho$,
\[
 e_\infty(\rho)\ge(\mu-\zeta\rho^{2/d})\rho-(1+\zeta)R_dL_{1,d}\,\mu^{1+d/2} .
\]
For the classical constant, $\max_\mu\big(\mu\rho-L_{1,d}\mu^{1+d/2}\big)=K_d\rho^{1+2/d}$. By scaling, $\max_\mu\big(\mu\rho-R_dL_{1,d}\mu^{1+d/2}\big)=R_d^{-2/d}K_d\rho^{1+2/d}=\theta_dK_d\rho^{1+2/d}$, and the maximum is attained at a multiple of $\rho^{2/d}$ that depends only on $d$. We choose $M_0$ large enough for this $\mu$ and let $\rho\to0$ and then $\zeta\to0$.
\end{proof}

For Theorem~\ref{thm:strong} we use the following facts from \cite[Sections 6 and 8]{G}. They hold along the limit \eqref{eq:limit} for every $c\in(0,1)$. In \cite[Section 8]{G} the condition that $c$ is small is used only to ensure that $p<1$. Note that $\rho_*<1$, because $a\le d$.
\begin{enumerate}[label=(G\arabic*),leftmargin=3em]
\item (Lemmas 4.1 and 6.1 there, and the beginning of Section 8.) A ground state of $H$ or $H_{tJ}$ has the same translation-averaged local spin limits as a certain state of the projected model with $h$ holes whose energy is $F_h+o(NJ)$. The latter can be replaced by an ensemble of states $\psi_s$ with $h$ holes, indexed by readings $s:\Lambda\to\R$ of the local singlet density, with the same limits, and with
\[
 \E\big[\langle K\rangle_s+JD_s\big]\le Y_h+o(NJ),\qquad D_s=\frac{-F_0}J-\sum_{\langle x,y\rangle}\langle P_{xy}\rangle_s .
\]
\item (Lemma 6.1 there, and the beginning of Section 8.) With $s_+=\max(s,0)$ we have $s_+\le a+o(1)$ uniformly, and
\[
 \E\sum_xs_+(x)\langle p_x\rangle_s=o(h),\qquad \E D_s\ge\E\sum_x\big(a-s_+(x)\big)-o(N) .
\]
\item (Lemmas 8.1 and 8.3 there, and the proof of Theorem 1.1.) Along a subsequence, let $1-p$ be the limit of $\frac1{aN}\E\sum_xs_+(x)$. If the states are ground states and $0<p<1$, then every translation-averaged local spin limit along a further subsequence is of the form \eqref{eq:mixture} with this number $p$.
\end{enumerate}

\begin{proof}[Proof of Theorem~\ref{thm:strong}]
We have $h/R^2=\delta R^d\,NJ=(c+o(1))NJ$, because $J=R^{-d-2}$. By \cite[Theorem 1.2]{G}, $\abs{X_h-Y_h}\le ChU^{-2/(d+1)}=o(hR^{-2})$. So it is enough to consider $Y_h$.

\emph{Upper bound.} Let $0<c<\rho_*$. In a cube of volume $hR^d/\rho_*$, which is asymptotically a fraction $c/\rho_*<1$ of the torus, we take $h$ polarized holes in the lowest states with Dirichlet conditions, and outside of the cube the undoped state of lowest energy. The side of the cube is much larger than $R$. The holes cost $\big(K_d\rho_*^{2/d}+o(1)\big)R^{-2}$ each, and the lost exchange energy is at most $J\,(a+o(1))\,hR^d/\rho_*=(a/\rho_*+o(1))\,hR^{-2}$. For the last bound note that the largest value of $\sum_{\langle x,y\rangle}P_{xy}$ on the torus is at most the sum of its largest values for the bonds inside and outside of the cube plus the number of bonds that cross the boundary of the cube, and this number is $o(hR^d)$. The total cost is $(\kappa_d+o(1))\,hR^{-2}$.

\emph{Lower bound.} We take a subsequence along which $R^2Y_h/h$ converges and the number $p\in[0,1]$ in (G3) exists. Let $m>0$, $\tau=m/(d+2)$, and $Q\ge(m+\tau)/a$. For every reading $s$ we apply Proposition~\ref{prop:general} with $\varepsilon=R^{-1}$, $\mu=mR^{-2}$, $\sigma=\tau R^{-2}$ and
\[
 V(x)=\mu-QR^{-2}s_+(x) .
\]
Let
\[
 \Phi(s)=\frac{2\tau^{-1/2}}{3\sqrt3}L_{\frac32,d}(m+\tau-Qs)_+^{(3+d)/2} .
\]
The last sum in \eqref{eq:general}, with its factor, is $R^{-2-d}\sum_x\Phi(s_+(x))=J\sum_x\Phi(s_+(x))$. The function $\Phi$ is convex and $\Phi(s)=0$ for $s\ge a$. So $\Phi(s)\le(1-s/a)\Phi(0)$ for $0\le s\le a$, and by (G2) $\Phi(s_+)\le(1-s_+/a)\Phi(0)+o(1)$ uniformly. This bound is linear in $s_+$, so its average is determined by $p$. By Corollary~\ref{cor:trace}, $\Phi(0)=R_dL_{1,d}m^{1+d/2}$. We take the expectation over the readings. By (G2) the potential costs $QR^{-2}\,\E\sum_xs_+(x)\langle p_x\rangle_s=o(NJ)$ for fixed $Q$. So
\[
 \liminf\frac{\E\langle K\rangle_s}{NJ}\ge(m-\zeta)c-(1+\zeta)R_dL_{1,d}\,m^{1+d/2}\,p .
\]
Here $m$, $Q$, $M_0\ge m+\tau$ and $\zeta$ were fixed in the limit $R\to\infty$. Now we let $\zeta\to0$. The resulting inequality holds for every $m>0$, and the left side does not depend on $m$. If $p=0$, the right side is unbounded in $m$, but the left side is bounded, since $D_s\ge0$ and $Y_h\le Ch/R^2$. So $p>0$. The maximum over $m$ is, as in the proof of Theorem~\ref{thm:infinite},
\[
 p\,\theta_dK_d\Big(\frac cp\Big)^{1+2/d} .
\]
By (G2) the exchange term satisfies $\liminf\E D_s/N\ge ap$. We add the two bounds, use (G1) and divide by $c$. Along the subsequence this gives
\begin{equation}\label{eq:final}
 \lim\frac{R^2Y_h}h\ge\theta_dK_d\Big(\frac cp\Big)^{2/d}+\frac{ap}c=\kappa_d\,\frac{d\,\theta_d\,q^{-2/d}+2q}{d+2},\qquad q=\frac{p\,\rho_*}c .
\end{equation}
For the last equation note that $K_d\rho_*^{2/d}=\frac d{d+2}\kappa_d$ and $a/\rho_*=\frac2{d+2}\kappa_d$. The right side of \eqref{eq:final} is smallest at $q=\theta_d^{d/(d+2)}$, where it has the value $\theta_d^{d/(d+2)}\kappa_d$. This proves (i).

If $c<\rho_*/q_d^+$, then in particular $c<\rho_*$, and the upper bound and \eqref{eq:final} give $d\,\theta_dq^{-2/d}+2q\le d+2$. The left side is a convex function of $q$, and so $q_d^-\le q\le q_d^+$. Hence $0<p\le q_d^+c/\rho_*<1$. For (ii) we start with a subsequence along which the local spin averages of the ground states converge, and pass to a further one as above. Then (ii) follows from (G3).
\end{proof}

\section{Remarks}\label{sec:remarks}

\subsection*{The scaling of the cells} A cell of side $l$, with a total spin of order $l^d$, determines its direction only up to an angle of order $l^{-d/2}$. This leads to the term $l^{-2d-2}h$ in our estimates. It has to be small compared with the energy $\varepsilon^2h$ of the holes, and this is the condition $l^{d+1}\gg\varepsilon^{-1}$. A single flipped spin next to a hole costs only $l^{-2}$, since the loops that compare it with the rest of the cell have length $l$. To stop a hole of momentum $\varepsilon$ on a line we need $l^{-2}\gg\varepsilon$, as for a delta potential. In one dimension the two conditions exclude each other. There the spins do not matter for $J=0$ on an open chain, since holes cannot exchange spins.

\subsection*{The loss} In the reduction to one-particle operators we lose the energy of the spins themselves. A slowly turning spin direction $\boldsymbol n(x)$ costs an energy proportional to $\abs{\nabla\boldsymbol n}^2$ per hole, in addition to the effect of the phases, and we have dropped it. An inequality for the phases that uses a part of this energy could therefore be true with the classical constant even if Corollary~\ref{cor:trace} is false with $1$ in place of $R_d$.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}